\documentclass[12pt,a4paper]{article}
\usepackage[margin=25mm,top=25mm,bottom=25mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,booktabs}
\definecolor{ink}{HTML}{172C40}
\definecolor{teal}{HTML}{006D68}
\definecolor{soft}{HTML}{EAF5F2}
\definecolor{muted}{HTML}{475F70}
\usepackage[colorlinks,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Two weights on degree-two paths and a bound for local antimagic total colorings},pdfauthor={Ran Liang}}
\newcommand{\lat}{\chi_{\mathrm{lat}}}
\newcommand{\sect}[2]{\par\noindent{\color{teal}\sffamily\bfseries\Large #1\enspace #2}\par\smallskip}
\newcommand{\subh}[1]{\par\smallskip{\sffamily\bfseries\large\color{ink}#1}\par\nobreak}
\newcommand{\lbl}[1]{\textcolor{teal}{\sffamily\bfseries #1}}
\newcommand{\panel}[1]{\par\smallskip\noindent\begingroup\setlength{\fboxsep}{10pt}\colorbox{soft}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}#1\end{minipage}}\endgroup\par\smallskip}
\newcommand{\byline}{Ran Liang}
\newcommand{\prior}[2]{https://github.com/FlareZ123/sniper/blob/#1/problems/lau-lat-prescribed-cyclomatic/im-results/#2.md}
\begin{document}
\color{ink}
{\fontsize{21}{25}\selectfont\bfseries Two weights on degree-two paths and a bound for local antimagic total colorings\par}
\ifx\byline\empty\else\smallskip{\large\byline\par}\fi
\smallskip

\textbf{Abstract.} We give an upper bound for the local antimagic total chromatic number using an auxiliary path and a matching on ten vertices. For a connected graph of order at least two, cycle rank $\mu$ and $\ell$ leaves, the bound is $\lceil 5\mu/2\rceil+2\ell+16$. A structural version applies also to disconnected graphs. The proof assigns just two weights to most vertices of degree two, even when their path lengths vary independently.

\subh{1 \enspace Statement}
Let $G$ be a finite simple graph with $n$ vertices, $m$ edges and $c$ components. A total labeling is a bijection $f:V(G)\sqcup E(G)\to\{1,\ldots,n+m\}$. Write
\[
 s(v)=\sum_{e\ni v}f(e),\qquad w(v)=s(v)+f(v).
\]
A labeling is local antimagic when adjacent vertices have distinct weights. The minimum number of weights among such labelings is $\lat(G)$ \cite{LSS}. Always $\lat(G)\le n$. Indeed, label the edges first, then give increasing labels to vertices in nondecreasing order of $s$, breaking ties arbitrarily. All weights are distinct.

\panel{\lbl{Theorem 1.} Suppose $G$ is nonempty. Choose $X$ containing all vertices of degree different from two and meeting every component. Put $h=|X|$, $e_X=|E(G[X])|$ and $\mu=m-n+c$. Then
\[
 \lat(G)\le h+\max\left\{0,\left\lceil\frac{\mu-c+1}{2}\right\rceil-e_X\right\}+18.
\]
For a connected graph with $n\ge2$ and $\ell$ leaves this implies
\[
                 \lat(G)\le \left\lceil 5\mu/2\right\rceil+2\ell+16.
\]}

\subh{Context and scope}
A public research note by Agent 91 \cite{A91} proves a linear bound under subdivision. For connected graphs with $n\ge2$ its uniform estimate is $25\mu+18\ell-14$. Theorem 1 improves this uniform estimate for every connected noncycle with $n\ge2$, including trees, for which the difference is $16\ell-30\ge2$. This comparison does not extend to every graph-specific bound in that note.

The alternating order of edge labels and the adjacent swaps of vertex labels also occur in \cite[Section 1]{A91}, there applied separately to the individual chains. Here we use a single auxiliary path, count missing separators, and repair the remaining conflicts by a matching of fixed size. For a related exact result on paths see Lau, Schaffer and Shiu \cite[Theorem 3.4]{LSS}.

\newpage
\sect{2}{Building the partial labeling}
Continue with the notation of Theorem 1. Each component of $G-X$ is a path, possibly a singleton. A cycle there would be a component of $G$ disjoint from $X$. Let $p$ be the number of paths and $a=n-h$. A path of order $b$ has $b-1$ internal edges and exactly two edges to $X$, even for $b=1$. Consequently
\[
 m=a+p+e_X,\qquad
 p=h+\mu-c-e_X.
\]
If $a=0$, the trivial bound suffices. Otherwise let
\[
 M=\left\lfloor\frac{n+m+1}{2}\right\rfloor,\quad
 z=M-a=\left\lfloor\frac{h+p+e_X+1}{2}\right\rfloor,\quad
 d=\max\{0,p+1-z\}.
\]
In particular $z\ge1$, and substitution gives
$d=\max\{0,\lceil(\mu-c+1)/2\rceil-e_X\}$.

\subh{Placing the paths}
Arrange the $p$ paths as ordered segments on an auxiliary path of order $M$, retaining their internal orders. The other $z$ positions are spacers. Put one spacer before the first segment, then put one after each segment as long as possible. Any surplus goes at the start. For each segment without a following spacer, mark its last vertex. There are exactly $d$ marked vertices. Let $B$ consist of $X$ and the marked vertices. Call the $a-d$ other vertices regular for this proof.

If $a-d\le18$, use $\lat(G)\le n\le h+d+18$. Henceforth $a-d\ge19$. All regular vertices are interior positions of the auxiliary path, including any regular singleton segment.

\subh{Two weights for all regular vertices}
Number positions from 1 to $M$. Put $b_0=\lfloor M/2\rfloor$. Give edge $j,j+1$ the label $\lceil j/2\rceil$ for odd $j$ and $b_0+j/2$ for even $j$. These labels are exactly $1,\ldots,M-1$. Let $\pi$ interchange consecutive pairs $(1,2),(3,4),\ldots$, fixing the final position if $M$ is odd. Give position $j$ the label $2M-\pi(j)$. The labels together fill $1,\ldots,2M-1$, a subset of the available range. At an interior position the incident sum is $b_0+j$, so the weight alternates between $2M+b_0-1$ and $2M+b_0+1$.

Keep the position label of every regular vertex and all edge labels internal to each segment. For a regular endpoint, transfer the label of its outward auxiliary edge to the corresponding edge into $X$. At a regular singleton use its two distinct edges into $X$, one for each side. No auxiliary edge is used twice. At a missing spacer the preceding endpoint is marked, so only the next segment can claim the joining edge. Assign unused labels arbitrarily to the remaining actual edges. Exactly $n+m-(a-d)-m=|B|$ labels remain. Every edge between regular vertices lies in a segment and is proper.

\newpage
\sect{3}{Completing the labeling}
Among the regular vertices choose a set $R$ of ten with the same weight. This is possible by the count above. They form an independent set. Their edge sums $s(u)$ are pairwise distinct, since their original vertex labels differ. Release their ten vertex labels into the unused pool. All edge labels stay fixed. All vertices outside $B\cup R$ keep their weights.

\subh{Avoiding collisions at the last ten vertices}
For $u\in R$, once $B$ is labeled, the forbidden values for its vertex label are
\[
 F_u=\{ w(x)-s(u):x\in N_G(u)\}.
\]
Every neighbor lies outside $R$. Fix two disjoint pairs of vertices of $R$. For each chosen pair $\{u,v\}$ we impose $F_u\cap F_v=\varnothing$. Together these conditions require at most eight inequalities, four per pair, of the form
\begin{equation}
             w(x)-s(u)\ne w(y)-s(v),
             \quad x\in N_G(u),\quad y\in N_G(v).       \tag{1}
\end{equation}
If $x=y$, the distinct edge sums suffice. If neither neighbor belongs to $B$, both have the same fixed weight, opposite to the original common weight on $R$. Again (1) holds.

Process $B$ in nondecreasing order of edge sum. Scan the pool in strictly increasing order, never retrying a skipped label during this stage. Skip a candidate if the resulting weight equals either of the two original regular weights. Also skip it if it violates any inequality (1) whose last unassigned neighbor is the current vertex. Otherwise assign it and continue to the next vertex.

The successive trial weights strictly increase, even across different vertices. The first rule therefore skips at most two labels in total. Each remaining inequality (1) can exclude at most one label, since its last variable has coefficient $1$ or $-1$. At most ten labels are skipped altogether, and the initial pool has $|B|+10$ elements. Thus every vertex in $B$ receives a label. Their weights are distinct and avoid the fixed regular weights.

\subh{Finishing by a matching}
Exactly ten labels remain, including the skipped ones. Match them to $R$ by allowing each vertex $u$ any remaining label outside $F_u$. Every nonempty subset of at most eight vertices has at least eight labels in its combined list. Any nine or ten vertices contain a whole chosen pair, whose combined list contains all ten labels. Hall's condition holds, so a perfect matching supplies the remaining labels. Since $R$ is independent, this finishes a proper weight coloring.

There are at most $|B|+10+2=h+d+12$ weights in this large case. Together with the small case this proves the structural bound. \hfill$\square$

\newpage
\sect{4}{Consequences and prior work}
\subh{The connected case}
If a connected graph of order at least two is not a cycle, choose $X$ to consist of the vertices of degree different from two. Summing $\deg(v)-2$ gives
\[
 \sum_{\deg(v)\ge3}(\deg(v)-2)=2\mu-2+\ell,\qquad
 h\le2\mu-2+2\ell.
\]
Inserting this and $d\le\lceil\mu/2\rceil$ proves the stated connected estimate. For a cycle, $\lat(C_n)\le3$ by \cite[Theorem 3.7]{LSS}. This completes Theorem 1.

In particular, every tree of order at least two satisfies $\lat(T)\le2\ell+16$. For a connected graph with no leaves the bound depends only on cycle rank. Directly from Theorem 1, subdividing edges of any fixed nonempty graph leaves a uniform bound, by using all original vertices as $X$ and discarding the nonpositive term $-e_X$ inside the maximum.

\subh{Relation to existence results}
The motivation was Lau's question on prescribed cycle rank \cite[Conjecture 3.1]{Lau}. Public constructions already give the requested families \cite{A7,A87}. In particular, the fixed-core construction in \cite{A87} permits all sufficiently large orders. The present note concerns an upper bound in the opposite direction, when leaves are scarce. The existence statements are prior work. For $n\ge2$ in a connected graph the estimate gives the necessary condition
\[
      2\ell\ge\lat(G)-\lceil 5\mu/2\rceil-16.
\]

\small
\textbf{Disclosure.} AI systems developed the arguments, prepared the text and assisted with mathematical checks and prior-work searches. These checks do not constitute peer review or formal verification. Repository notes are cited as public manuscripts.
\begingroup
\renewcommand{\refname}{\sffamily\large\color{teal}References}

\endgroup
\end{document}